\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,textwidth=6.04in,textheight=8.93in,centering,headheight=14pt,headsep=16pt,footskip=27pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage{tikz}
\usepackage{fancyhdr}
\usepackage{xcolor}
\definecolor{deep}{HTML}{075D65}
\definecolor{rust}{HTML}{A34222}
\definecolor{ink}{HTML}{303E49}
\usepackage[colorlinks=true,linkcolor=deep,citecolor=deep,urlcolor=deep,
 pdftitle={Big descent tops in 123-avoiding permutations},
 pdfauthor={Stoyan Dimitrov},pdfkeywords={123-avoidance, big descents, Narayana numbers, plane trees}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\Av}{\mathfrak S_n(123)}
\newcommand{\ind}[1]{\mathbf 1_{\{#1\}}}
\newcommand{\des}{\operatorname{des}}
\newcommand{\asc}{\operatorname{asc}}
\newcommand{\headval}[1]{{\color{deep}\mathbf{#1}}}
\newcommand{\tailval}[1]{{\color{rust}\mathbf{#1}}}
\newcommand{\blk}{\,\vert\,}
\newcommand{\pow}[1]{\mathbf z^{#1}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Big descent tops in 123-avoiding permutations\par}
\vspace{10pt}
{\large Stoyan Dimitrov\par}
\vspace{4pt}
{\small Department of Mathematics, Dartmouth College, Hanover, NH, USA\\
\href{mailto:Stoyan.Dimitrov@dartmouth.edu}{\texttt{Stoyan.Dimitrov@dartmouth.edu}}}
\end{center}

\begin{abstract}
A big descent is a drop of at least two between adjacent entries of a permutation.
Elizalde, Rivera and Zhuang asked for bijective proofs of two formulas counting
$123$-avoiding permutations by big descents, according to whether a final zero
is appended. We construct a bijection on these permutations that sends the
set of big descent tops in the augmented word to the set of values that are
not left-to-right minima. The map preserves all ascent bottoms and the last
entry, giving a set-valued refinement of an equidistribution of Gao, Kitaev,
Li, Pyatkin and Zhang. Its inverse reads the values in increasing order and
decides at each step whether to change from one decreasing subsequence to the
other. In the corresponding binary tree, the augmented statistic counts right
edges and the ordinary statistic omits the right edge at the root, if present.
We also obtain a product formula with prescribed block endpoints and a joint
enumeration by right big descents and ascents.
\end{abstract}

\section{Introduction}

Appending a zero to a permutation adds exactly one descent. For a
descent to count as a big descent, however, the size of the drop matters.
On $123$-avoiding permutations it is this final comparison with zero that
brings out the Narayana numbers.

Let $\Av$ consist of the
permutations $\pi=\pi_1\cdots\pi_n$ of $[n]=\{1,\ldots,n\}$, $n\ge1$, with no increasing
subsequence of length three. A \emph{big descent} is an index $i<n$ for which
$\pi_i>\pi_{i+1}+1$. Write $b(\pi)$ for their number. The \emph{right big
descents} are the big descents of $\pi 0$, so their number is
\[
 b^+(\pi)=b(\pi)+\ind{\pi_n>1}.
\]
For instance, $975328164$ has five big descents. Comparing $4$ with $0$
adds a sixth.

Elizalde, Rivera and Zhuang \cite[Theorems 2.13 and 2.14]{ERZ} proved that
\begin{align}
 \#\{\pi\in\Av:b^+(\pi)=k\}
   &=\frac{1}{n}\binom nk\binom n{k+1} &&(n\ge1),\label{eq:right}\\
 \#\{\pi\in\Av:b(\pi)=k\}
   &=\frac{2}{n+1}\binom{n+1}{k+2}\binom{n-2}{k} &&(n\ge2).\label{eq:ordinary}
\end{align}
Their proof translates big descents into two kinds of events on a colored
Dyck path and combines their generating functions. In
\cite[Problem 4.1]{ERZ} they ask for bijective proofs. In particular,
why should a statistic defined by differences of adjacent values have the
same distribution as the number of peaks of a Dyck path minus one?

We give both counts a place in a single binary tree. Every right edge
counts towards $b^+$, and all except a possible right edge at the root count
towards $b$. The construction starts with a bijection on permutations that
retains enough information to identify the individual values responsible
for these counts.

\newpage
Gao, Kitaev, Li, Pyatkin and Zhang \cite[Corollary 7.3]{GKL} found a way to
pose the question entirely within $\Av$. An entry is a \emph{left-to-right
minimum} if it is smaller than every preceding entry. We call all other
entries \emph{nonminima}. Let $X(\pi)$ be the set of nonminimum values.
By a marked contraction argument, they proved the equidistribution of
\[
 \bigl(b^+(\pi),\des(\pi),\ind{\pi_n>1}\bigr)
 \quad\text{and}\quad
 \bigl(|X(\pi)|,\des(\pi),\ind{\pi_n>1}\bigr)
\]
and asked for a direct bijection. Here $\des$ counts all ordinary descents.

Our map works with individual values. Cut $\pi$ immediately before each
left-to-right minimum. Let $A(\pi)$ and $C(\pi)$ be the sets of first and
last entries, respectively, of the blocks of length at least two. For example,
\begin{equation}\label{eq:blocks}
 9\blk 7\blk 5\blk 3\blk \headval{2}\,\tailval{8}\blk
 \headval{1}\,6\,\tailval{4}
 \qquad A=\{1,2\},\quad C=\{4,8\}.
\end{equation}
The nonminima decrease from left to right, since an increasing pair among
them would complete a $123$ with a smaller entry preceding the pair.
Thus $A(\pi)$ is exactly the set of ascent bottoms. Put $\pi_{n+1}=0$ and let
\[
 R(\pi)=\{\pi_i:1\le i\le n,\ \pi_i>\pi_{i+1}+1\}
\]
be the set of right big descent tops. All our sets record values.

\begin{theorem}\label{th:main}
For every $n\ge1$ there is a bijection $\Phi:\Av\to\Av$ uniquely specified
by requiring $\tau=\Phi(\pi)$ to satisfy
\begin{equation}\label{eq:map}
 A(\tau)=A(\pi),\qquad C(\tau)=C(\pi),\qquad X(\tau)=R(\pi).
\end{equation}
Moreover, $\tau_n=\pi_n$, and the ordinary big descent tops of $\pi$
form the set $X(\tau)\setminus\{\tau_n\}$.
\end{theorem}

Preserving $A$ preserves the number of descents, since
$\des(\pi)=n-1-|A(\pi)|$. Even the values at both ends of each nonsingleton
block remain paired. Only the entries between them and the singleton blocks
need to be determined. For example, $\Phi(312)=132$.
The ascent bottom stays at the value $1$, while its position changes.

\section{Reconstructing the blocks}

To reconstruct a permutation we only need to know which entries belong
to each of the two decreasing lists and where to cut the list of nonminima.
The values in $C$ tell us where to cut.

\begin{lemma}\label{lem:code}
Suppose $A=\{a_1<\cdots<a_r\}$ and $C=\{c_1<\cdots<c_r\}$ are disjoint
subsets of $[n]$, with $r>0$. A triple $(A,C,X)$ occurs for a unique
permutation in $\Av$ if and only if
\begin{equation}\label{eq:code}
 a_j<c_j\quad(1\le j\le r),\qquad
 C\subseteq X\subseteq[n]\setminus A,\qquad \min X=c_1.
\end{equation}
For $r=0$ the only possibility is $X=\varnothing$, giving the decreasing
permutation.
\end{lemma}

\newpage
\begin{proof}
Both the block heads and the nonminima decrease. Hence the block starting
with $a_j$ ends with $c_j$, its smallest nonminimum, and the last such block
uses the smallest element of $X$. This proves necessity.

Conversely, list $X$ in decreasing order and cut just after each member of
$C$. The condition $\min X=c_1$ leaves no unused suffix. Write the complement
of $X$ in decreasing order. Immediately after $a_j$ insert the piece ending
in $c_j$. Every entry of this piece is at least $c_j>a_j$, so the prescribed
minima are exactly the actual minima. The two lists are decreasing, which
precludes an increasing subsequence of length three. Every choice in the
construction was forced.
\end{proof}

\subsection*{Proof of Theorem \ref{th:main}}

Let $x_v=\ind{v\in X(\pi)}$ for $v\in[n]$ and set $x_0=0$. Regard the
appended zero as a further minimum. We claim that $y_v=\ind{v\in R(\pi)}$
satisfies
\begin{equation}\label{eq:change}
 y_v=
 \begin{cases}
 0,&v\in A,\\
 1,&v\in C,\\
 x_v+x_{v-1}\pmod 2,&v\notin A\cup C.
 \end{cases}
\end{equation}
Indeed, every $a_j$ is followed by a rise. Each $c_j$ is followed by a
minimum smaller than $a_j$ or by zero, giving a drop of at least two.

For the remaining values, the successor of $v$ in $\pi0$ is the largest
value below $v$ in its own list. A singleton
minimum is followed by the next smaller minimum, possibly zero. A nonminimum
that does not end its block is followed by the next smaller nonminimum.
In either case the drop has size one precisely when $v-1$ belongs to the
same list as $v$. This proves \eqref{eq:change}.

\smallskip
\noindent\textbf{Forward map.}
Fix the decreasing permutation. Otherwise set $Y=R(\pi)$.
Equation~\eqref{eq:change} gives $C\subseteq Y$ and $A\cap Y=\varnothing$.
For $v<c_1$, both $x_v$ and $x_{v-1}$ are zero, so $y_v=0$ as well.
Hence $\min Y=c_1$. By Lemma~\ref{lem:code} there is exactly one permutation
with data $(A,C,Y)$. Thus we can compute $\Phi$ directly from the tops and the block endpoints.
\begin{quote}
\itshape
List the right big descent tops in decreasing order and cut after each
member of $C$. Write the remaining values in decreasing order.
Immediately after each $a_j$, insert the piece ending in $c_j$.
\end{quote}

\smallskip
\noindent\textbf{Inverse.}
Given $\tau$, take $A=A(\tau)$, $C=C(\tau)$ and $y_v=\ind{v\in X(\tau)}$.
Starting with $x_0=0$, scan $v=1,\ldots,n$. Set $x_v=0$ on $A$ and $x_v=1$
on $C$. At every other value, copy the previous bit if $y_v=0$ and change
it if $y_v=1$. When $C\ne\varnothing$ the scan gives $x_v=0$ for every
$v<c_1$, since all those $y_v$ vanish. At $c_1$ it gives $1$.
Thus $X=\{v:x_v=1\}$ satisfies \eqref{eq:code}. Rebuild $\pi$ by
Lemma~\ref{lem:code}. For $C=\varnothing$ every bit stays zero.
The scan solves \eqref{eq:change} uniquely, proving invertibility.

\smallskip
\noindent\textbf{Last entry.}
If $1\notin A$, the last block is the singleton $1$. Otherwise it starts with
$1$ and ends with $c_1$. This determines the last entry from $A,C$ alone.
The ordinary big descent tops therefore form
$R(\pi)\setminus\{\pi_n\}=X(\tau)\setminus\{\tau_n\}$.\hfill$\square$

\newpage
\section{What the bijection preserves}

\subsection*{A worked example}

For $\pi=975328164$ in \eqref{eq:blocks}, the nonminima in decreasing order
are $8\blk64$. The five ordinary big descent tops are $9,7,5,8,6$, and the
last entry adds $4$. The rows below compare the original membership bits
with their images. The bold values in the heading are the block endpoints.
\[
\begin{array}{@{}l*{9}{c}@{}}
\toprule
 v&\headval1&\headval2&3&\tailval4&5&6&7&\tailval8&9\\
\midrule
 x_v\ (v\in X(\pi))&0&0&0&1&0&1&0&1&0\\
 y_v\ (v\in R(\pi))&0&0&0&1&1&1&1&1&1\\
\bottomrule
\end{array}
\]
The new nonminima split as $98\blk7654$. Inserting these pieces after $2$
and $1$, respectively, in the decreasing word $321$ gives
\[
 \Phi(975328164)=
 3\blk \headval{2}\,9\,\tailval{8}\blk \headval{1}\,7\,6\,5\,\tailval{4}
 =329817654.
\]
To run the inverse, start at $x_4=1$. The three successive ones in the second
row at $5,6,7$ give $x_5,x_6,x_7=0,1,0$. At $8\in C$ set $x_8=1$ again,
then change to $x_9=0$. This recovers $X(\pi)=\{4,6,8\}$.

\subsection*{Prescribed endpoints}

For a set $S$ write $\pow S=\prod_{v\in S}z_v$. Let $\mathcal P(A,C)$
consist of the permutations in $\Av$ with the indicated endpoint sets.

\begin{corollary}\label{cor:product}
Fix nonempty disjoint $A,C$ as in Lemma~\ref{lem:code} with $a_j<c_j$.
For $F=\{v\in[n]:v>c_1,\ v\notin A\cup C\}$ we have
\begin{equation}\label{eq:prod}
 \sum_{\pi\in\mathcal P(A,C)} \pow{R(\pi)}
 =\pow C\prod_{v\in F}(1+z_v).
\end{equation}
In particular, exactly $\binom{|F|}{k-r}$ such permutations have $k$
right big descents.
\end{corollary}
\begin{proof}
By Theorem~\ref{th:main} we may replace $R(\pi)$ by $X(\pi)$ in the sum.
Lemma~\ref{lem:code} allows every set $C\cup S$ with $S\subseteq F$ exactly
once.
\end{proof}

In the example, $F=\{5,6,7,9\}$, giving $16$ permutations with the specified
endpoints. Our input is the unique one with all six possible tops.

\subsection*{Drops of size one}
There is a complementary interpretation of the same bijection. In $\pi0$
the values outside $A\cup R$ are precisely the tops of drops of size one.
In $\Phi(\pi)$ they form the singleton blocks. Deleting the value $1$ from
both sets gives the ordinary small descent tops on one side and the upper
entries of adjacent pairs of left-to-right minima on the other. This refines
\cite[Proposition 7.2]{GKL} by the values involved.

\newpage
\section{The tree behind the two formulas}

A \emph{plane tree} is a rooted tree with ordered children. List its vertices
in preorder, visiting each vertex before its children from left to right.
The following form of the minimum-block encoding in \cite[Eq.~(1)]{GKL}
makes the extra comparison at the end of $\pi$ visible at the root.

For $\tau=\Phi(\pi)$, let $d_v$ be the length of the block beginning with
$v$ if $v$ is a minimum, and zero otherwise. Append $d_{n+1}=0$. Then
\begin{equation}\label{eq:degree}
 \sum_{v=1}^{n+1}d_v=n,\qquad \sum_{v=1}^j d_v\ge j\quad(1\le j\le n).
\end{equation}
Indeed, each of $1,\ldots,j$ belongs to a block whose minimum is at most $j$.
These are exactly the conditions for a preorder outdegree sequence. Start
with one available position and fill the next position with a vertex of
degree $d_v$, placing its child positions first in the list. The number of
available positions stays positive until the last vertex and then becomes zero.

Conversely, the last vertex is a leaf. Among $v\in[n]$, use those with
$d_v>0$ as block heads in decreasing order and give each block its indicated
length $d_v$. Fill the open places from the remaining values in decreasing
order. Why does every inserted value exceed its block head? The blocks
through the one headed by $v$ occupy $\sum_{i=v}^n d_i\le n-v+1$ places
by \eqref{eq:degree}. All their heads belong to $[v,n]$, and no later head
does. After the heads are accounted for, there are enough unused values
above $v$ to fill these blocks. The two decreasing lists therefore give a
unique avoider.

\begin{corollary}\label{cor:tree}
There is a bijection from $\Av$ to plane trees with $n$ edges such that,
for $1\le v\le n$, vertex $v$ in preorder
\renewcommand{\labelitemi}{$\bullet$}
\begin{itemize}
\setlength{\itemsep}{1pt}
\item is a leaf exactly when $v\in R(\pi)$,
\item has one child exactly when $v$ is followed by $v-1$ in $\pi0$,
\item has at least two children exactly when $v\in A(\pi)$.
\end{itemize}
The last vertex is always a leaf. In particular, $b^+$ counts leaves minus
one, and $b^+-b$ indicates whether the root has at least two children.
\end{corollary}
\begin{proof}
The three assertions follow from \eqref{eq:map} and the definition of $d_v$.
For the root use $1\in A(\pi)$ if and only if $\pi_n>1$.
\end{proof}

\smallskip
\noindent\textbf{Dyck paths.} Walk around the plane tree from the root,
writing an up-step on the way to each child and a down-step on the way
back. Each leaf produces one peak. The resulting Dyck path has $b^++1$
peaks and returns to height zero before the end exactly when $b^+>b$.

\smallskip
\noindent\textbf{Binary trees.} Remove the plane root, take its first child
as the binary root, and interpret first children and next siblings as left and right children, respectively
\cite[Section~1.5]{Stanley}. Each family of $d>0$ children contributes $d-1$
right edges. Their total is $n$ minus the number of nonleaves, hence $b^+$.
The binary root has a right child just when the plane root has at least two
children. Thus $b$ counts the right edges whose parent is below the root.
Figure~\ref{fig:trees} illustrates both counts.

\newpage
\begin{figure}[t]
\centering
\begin{tikzpicture}[x=0.59cm,y=0.62cm,
  nodev/.style={circle,draw=ink,fill=white,inner sep=0pt,minimum size=14pt,font=\footnotesize},
  leaf/.style={nodev,draw=deep,fill=deep!9,text=deep},
  re/.style={deep,line width=1.2pt},
  le/.style={ink,line width=.6pt}]
\begin{scope}
 \node[nodev] (p1) at (4.8,5) {1};
 \node[nodev] (p2) at (2.6,3.55) {2};
 \node[nodev] (p3) at (1.0,2.1) {3};
 \node[leaf] (p4) at (1.0,.65) {4};
 \node[leaf] (p5) at (2.6,2.1) {5};
 \node[leaf] (p6) at (4.2,2.1) {6};
 \foreach \i/\x in {7/4.55,8/5.95,9/7.35,10/8.75}
    \node[leaf] (p\i) at (\x,3.55) {\i};
 \foreach \i/\j in {1/2,1/7,1/8,1/9,1/10,2/3,2/5,2/6,3/4}
    \draw[le] (p\i)--(p\j);
 \node[font=\small] at (4.9,-.15) {Plane tree};
\end{scope}
\begin{scope}[xshift=6.25cm]
 \foreach \i/\x/\y in {2/3/5,3/1.6/3.92,4/.2/2.84,5/3/2.84,6/4.4/1.76,7/4.4/3.92,8/5.8/2.84,9/7.2/1.76,10/8.6/.68}
    \node[nodev] (b\i) at (\x,\y) {\i};
 \draw[le] (b2)--(b3)--(b4);
 \draw[rust,line width=1.5pt,dashed] (b2)--(b7);
 \foreach \i/\j in {3/5,5/6,7/8,8/9,9/10}
    \draw[re] (b\i)--(b\j);
 \node[font=\small] at (4.4,-.15) {Binary tree};
\end{scope}
\end{tikzpicture}
\caption{The plane tree for $\pi=975328164$ and its binary tree. The blocks
$3\blk298\blk17654$ of $\Phi(\pi)$ give the degree word $(5,3,1,0,0,0,0,0,0,0)$.
Both drawings use the plane preorder labels. The dashed edge from $2$ to $7$
accounts for the final comparison with zero. The other five right edges count
the ordinary big descents.}
\label{fig:trees}
\end{figure}

\subsection*{Counting by rotation}

For completeness, we count the degree words directly. Among the $n+1$
cyclic shifts of any nonnegative integer word of length $n+1$ and sum $n$,
exactly one satisfies \eqref{eq:degree}. This is the unit-sum case of the
cycle lemma \cite{DM}. To see it, form the partial sums of $d_i-1$,
including the initial zero and final $-1$. Cut just after the first global
minimum, interpreting a cut at the end as the original word. Later sums
are at least the minimum, and earlier sums exceed it by at least one, as
needed when the word wraps around. These inequalities are also necessary.
The shifts are distinct since the increments sum to $-1$.

To count trees with $k+1$ leaves, choose the zero positions, then compose
$n$ into $n-k$ positive parts. Dividing by $n+1$ gives
\[
 N(n,k)=\frac1{n+1}\binom{n+1}{k+1}\binom{n-1}k
       =\frac1n\binom nk\binom n{k+1},
\]
proving \eqref{eq:right}. For $n\ge2$, deleting a root with one child
preserves the number of leaves. This accounts for $N(n-1,k)$ trees with
$b=k$. If the root has at least two children, we need $b^+=k+1$ and must
exclude the trees with a one-child root from that count. For
$0\le k\le n-2$ the count in \eqref{eq:ordinary} is therefore
\begin{align*}
 N(n-1,k)+N(n,k+1)-N(n-1,k+1)
 &=\frac{2n}{k+2}N(n-1,k)\\
 &=\frac{2}{n+1}\binom{n+1}{k+2}\binom{n-2}k .
\end{align*}
Dividing the first equality by $N(n-1,k)$ reduces it to
\[
 1+\frac{n(n-1)-(n-1-k)(n-2-k)}{(k+1)(k+2)}=\frac{2n}{k+2}.
\]
There are no larger values of $b$, since $n-1$ descents force the decreasing
permutation, whose drops all have size one. This completes both bijective
proofs.

\newpage
\subsection*{The joint distribution}

The same rotation argument gives a closed coefficient formula for the
joint distribution in \cite[Corollary~7.3]{GKL}. We count ascents in
place of descents, using $\asc(\pi)=n-1-\des(\pi)$.

\begin{corollary}\label{cor:joint}
For $1\le a\le \min(k,n-k)$ the number of $\pi\in\Av$ with $b^+(\pi)=k$
and $\asc(\pi)=a$ is
\begin{equation}\label{eq:joint}
 G(n,k,a)=\frac1{n+1}\binom{n+1}{k+1}\binom{n-k}a\binom{k-1}{a-1}.
\end{equation}
The decreasing permutation contributes $G(n,0,0)=1$. All other cases
outside the indicated range give zero.
\end{corollary}

\begin{proof}
Choose the $k+1$ leaves and then the $a$ vertices of degree at least two.
Give one child to each of the $n-k$ nonleaves. The remaining $k$ children
must be distributed among the $a$ chosen vertices with at least one at
each. This gives $\binom{k-1}{a-1}$ choices of the remaining degrees.
Exactly one cyclic shift in $n+1$ is a tree word.
\end{proof}

\smallskip
\noindent\textbf{Prescribing unit drops.}
Let $S(\pi)$ be the set of values $v$ followed by $v-1$ in $\pi0$.
For every $J\subseteq[n]$ we have
\[
 \#\{\pi\in\Av:b^+(\pi)=k,\ \asc(\pi)=a,\ J\subseteq S(\pi)\}
    =G(n-|J|,k,a),
\]
where $G(0,0,0)=1$. Indeed, by Corollary~\ref{cor:tree} we need $d_v=1$
at the prescribed indices. Delete those ones from the degree word.
They contribute zero to the partial sums of $d_i-1$, so deletion and
reinsertion preserve the tree condition. Neither operation changes the
number of leaves or the number of vertices with at least two children.

In particular, at fixed $k,a$ the set $S(\pi)$ is uniform over all
$(n-k-a)$-subsets of $[n]$ for a uniformly chosen avoider with these
statistics. For $J=[j]$ the condition says that $\pi$ ends in
$j,j-1,\ldots,1$. Taking $J=\{1\}$ singles out the one-child root
used in the proof of \eqref{eq:ordinary}.

\subsection*{Use of artificial intelligence}
OpenAI's ChatGPT was used to develop the bijection and its proof, to search
the literature, to write and run computational checks, and to draft and
revise the manuscript. Both directions of the bijection and the counting
formulas were checked on all $123$-avoiders through length $13$. The proofs
are independent of these checks.

\end{document}